\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor,booktabs}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{muted}{HTML}{494949}
\hypersetup{pdftitle={Small doubling and the rank of a covering progression},
pdfauthor={Mack Grenfell},
pdfsubject={Mathematics and writing by GPT-6.3 Astra (Codex), directed by Mack Grenfell. Revision and Lean proofs by Codex. Checks by Claude Opus, Claude Sonnet and Codex},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{muted}\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}
{1.25ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.6ex plus -1ex minus -.2ex}
{1ex plus .2ex}{\normalfont\normalsize\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagonref}{\href{https://hexagonmath.org/2612.10513}{hexagon:2612.10513}}
\begin{document}
\thispagestyle{first}
\widowpenalty=9000\clubpenalty=9000
\begin{center}
{\fontsize{23}{27}\selectfont Small doubling and the rank\\of a covering progression\par}
\vspace{4mm}
Mack Grenfell\\[1mm]
28 December 2026 \quad Revised 29 December 2026
\end{center}

\begin{abstract}\noindent
Let $A$ be a finite nonempty subset of an abelian group with
$|A+A|\le K|A|$, $K\ge2$. We cover $A$ by translates of one proper
symmetric coset progression of size at most $|A|$ and rank at most
$\lfloor\log_2 K+1\rfloor$. The number of translates is
$K^{O((\log\log K)^3)}$ as $K\to\infty$. In torsion-free groups
this gives the scale proposed by Green and Tao in Remark~1.9 of
\cite{green-tao}. We prove a version with arbitrarily small positive
rank slack and give a tradeoff with the number of translates.
The proof uses a convex cover from \cite{cover} and two orders of
compression, one on box parameters and one on window positions.
\end{abstract}

\section{Rank and translate count}\label{sec:angular-rank}
Throughout $A$ is a finite nonempty subset of an abelian group $G$.
We use natural logarithms unless the base is shown.

Write $\kappa=\log_2 K$ and $L=2+\kappa$. A symmetric coset box is
\[
 P=\left\{u+\sum_{i=1}^r n_ix_i:
       u\in H,\ n_i\in\Z,\ |n_i|\le l_i\right\},
\]
where $x_i\in G$, $H$ is a finite subgroup and the $l_i$ are positive integers. The rank is $r$. In rank zero $P=H$. The box is $m$-proper if the parametrization stays
injective with bounds $ml_i$. Proper means $1$-proper.

\begin{theorem}\label{thm:angular-rank}
Let $|A+A|\le K|A|$ with $K\ge2$, and let $0<\varepsilon\le1$.
Write $j=\lfloor\kappa+\varepsilon\rfloor$. For integers $m\ge1$ and
$0\le h\le\kappa$, the set $A$ is covered by at most
\[
 (3m)^{j+h}\exp\left(O\left(
 \kappa\log(L/\varepsilon)\left(1+\log\frac{L}{1+h}\right)^2\right)\right)
\]
translates of a symmetric $m$-proper coset box of size at most $|A|$
and rank at most $j+h$. The implied constant is absolute.
\end{theorem}

For torsion-free groups Green and Tao \cite[Theorem 1.7]{green-tao}
obtained rank $j$ and size at most $|A|$ with
$\exp(O(K^3\log^3 K))\varepsilon^{-O(K)}$ translates.
At $h=0$ and $\varepsilon=m=1$ we obtain
$K^{O((\log\log K)^3)}$ translates for large $K$.
This reaches the scale proposed in their Remark 1.9. The progression
is proper, and in a torsion-free group its subgroup is trivial.
Taking $h$ proportional to $\kappa$ reduces the logarithm of the
translate count to $O(\kappa\log L)$ for fixed proportion, $\varepsilon$ and $m$.

\subsection{Earlier results and the starting cover}

Bilu's result and its quantitative development by Green and Tao
are discussed in \cite[Section 1]{green-tao}. Sanders
\cite[Section 12.7]{sanders} also discusses lowering the cost of
compression. For integer sets satisfying a non-degeneracy condition,
van Hintum and Keevash \cite[Theorem 1.4]{local} give a cover of
rank $\lfloor\log_2(|A+A|/|A|)\rfloor$ with a size factor depending
on the parameters of that condition.

A symmetric convex coset progression has the form
$H+\phi(\Lambda\cap Q)$, where $Q$ is an origin-symmetric convex
body, $\Lambda$ is a full lattice in the same space and $\phi$ is
a homomorphism from $\Lambda$ to $G$. Its rank is the lattice rank.
It is proper if the parametrization by pairs is injective.
Raghavan \cite[Theorem 1.4]{raghavan} gives a convex coset cover with
rank, log translate count and log size ratio at most $O(\kappa\log L)$.
For integer sets Vost\v r\'ak \cite[paper 02, Corollary 1.5]{vostrak}
states a box bound of rank at most $\lceil5\log_2(2K)\rceil$,
size at most $|A|$ and log translate count $O(\kappa\log L)$ for
fixed properness. We have not verified that manuscript and do not
use its claims. Lovett and Regev \cite[Theorem 1.4]{lr} give examples
requiring $K^{\Omega(\log\log K)}$ translates for boxes of rank
$O(\log K)$ and size at most $|A|$. Polynomial Freiman--Ruzsa over
the integers, which allows convex bodies, remains open.

Our starting point is Theorem~4 of the companion preprint
\cite{cover}. With $d=\log(3K)$ sufficiently large and
$p=u=\log(2d)$ it gives a cover by $\exp(O(du))$ translates of a
proper symmetric convex coset progression of rank $O(d)$ and size
at most $|A|\exp(O(du))$. For smaller $K$ use a fixed sufficiently
large upper bound here only. Since $\kappa\ge1$, in either case
the rank is $O(\kappa)$ and both logarithmic costs are
$O(\kappa\log L)$. This input uses the weak polynomial Freiman--Ruzsa
theorem of Gowers, Green, Manners and Tao \cite[Theorem 1.3]{ggmt}
on a lifted set. That theorem by itself controls the affine dimension
of a large subset.

The proof uses two orders of compression, building on \cite[Lemma 2.8]{green-tao}. In a moving window we
compress the longest parameter intervals first. A concentration on
short axes can then pay for fixing some of those parameters. In the
space of window positions we compress the angles associated to short
relations first. A large projection there locates many old translates
that can be merged when we quotient by those relations. We keep
both savings estimates for every initial segment. This lets us
choose the number of dimensions to remove at each step.

\section{Passing to boxes and projecting relations}
Projection to remove relations in a coset progression goes back to
Tao and Vu \cite[Section 5]{tv}. For related comparisons between
convex progressions and boxes see \cite{john}.
We record how to keep the losses within $(2+r)^{O(r)}$. In Euclidean coordinates, $\det\Lambda$ denotes the covolume in the span of a lattice $\Lambda$.

\begin{lemma}\label{lem:sr-inner}
A proper symmetric convex coset progression of rank $r$ is covered by $(2+r)^{O(r)}$ translates of a proper symmetric coset box contained in it, of no higher rank and with the same subgroup.
\end{lemma}
\begin{proof}
Restrict the lattice $\Lambda$ and body $Q$ to the span of $\Lambda\cap Q$, writing $r$ for the resulting dimension. In dimension zero the subgroup alone suffices. Assume $r>0$. Take as coordinate basis an $r$-tuple from $\Lambda\cap Q$ of maximum absolute determinant. Then $\Z^r\subset\Lambda$, the body contains the unit $\ell^1$ ball, and $\Lambda\cap Q\subset[-1,1]^r$ by column replacement.

Choose $v_i\in\Lambda$ successively of least Euclidean length $\lambda_i$ outside the span of the previous vectors. In orthonormal coordinates adapted to their flag the box of radii $\lambda_i/(3\sqrt r)$ packs by $\Lambda$. Indeed, a nonzero difference with last nonzero coordinate $j$ has length below $\lambda_j$. Thus
\[
 \det\Lambda\ \ge\ \prod_{i=1}^r\frac{2\lambda_i}{3\sqrt r}.
\]
Take the integer box on $v_i$ of radii $a_i=\lfloor 1/(r^{3/2}\lambda_i)\rfloor$. It lies in the unit $\ell^1$ ball. Replacing the radii by $\lfloor a_i/2\rfloor$ leaves at least $(2+r)^{-O(r)}/\det\Lambda$ points by the determinant bound and $2\lfloor t/2\rfloor+1\ge t/2$ for $t\ge0$. A maximal disjoint family of translates of this smaller box centered at points of $\Lambda\cap Q$ lies in $\Lambda\cap[-2,2]^r$, which has at most $5^r/\det\Lambda$ points by counting cosets of $\Z^r$. Differences of the smaller box lie in the original box, giving the asserted cover. Delete zero radii.
\end{proof}

For a proper coset box $P$ of positive rank, use normalized lattice coordinates
\[
 \Lambda=\prod_i l_i^{-1}\Z,\qquad
 \phi(z)=\sum_i l_iz_i x_i+H\in G/H,\qquad
 \mathcal K=\ker\phi.
\]

\begin{lemma}\label{lem:sr-project}
Let $V$ be a subspace spanned by elements of $\mathcal K$.
The box $P$ is covered by $(2+r)^{O(r)}$ translates of a proper
symmetric coset box of rank at most $r-\dim V$ and size at most
\[
 (2+r)^{O(r)}|P|\det(\mathcal K\cap V).
\]
We use determinant one in dimension zero. The same translates cover
the images, including $H$, of all $z\in\Lambda$ whose orthogonal
projection onto $V^\perp$ has length at most $\sqrt r$.
\end{lemma}
\begin{proof}
Whenever a nonzero vector of the orthogonal projection of
$\mathcal K$ onto $V^\perp$ has length less than $4\sqrt r$, adjoin
a preimage to the span. Each step multiplies $\det(\mathcal K\cap V)$
by at most $4\sqrt r$, by the base-times-height formula followed by
saturation. There are at most $r$ steps, whose total cost is
absorbed by the stated factor. Denote the final space again by $V$
and its orthogonal quotient map by $\pi$.

The sublattice $\Lambda\cap V$ is primitive, so its basis extends to a basis of $\Lambda$. The remaining vectors project to a basis of $\Lambda'=\pi\Lambda$. Define $H'$ by $H'/H=\phi(\Lambda\cap V)$. It is finite since $\mathcal K\cap V$ has full rank in $V$. Factoring covolumes and taking the index in $\Lambda\cap V$ gives
\[
 \frac{|H'|}{\det\Lambda'}=
 \frac{|H|\det(\mathcal K\cap V)}{\det\Lambda}.
\]
The induced map $\Lambda'\to G/H'$ has kernel $\pi\mathcal K$, as is seen by subtracting a representative in $\Lambda\cap V$. Lift it to $G$ on a basis. The ball of radius $\sqrt r$ on $\Lambda'$ with subgroup $H'$ thus gives a proper progression containing $P$.
It also contains the additional images in the statement, since
further projections can only decrease length.

Put $r'=\dim V^\perp$. The ball has at most $(6r)^{r'}/\det\Lambda'$ lattice points. Indeed, choose $r'$ independent projections of the vectors $e_i/l_i$, all of length at most one. The sublattice they generate has a fundamental parallelepiped contained in the ball of radius $r'$. In each coset of the sublattice, count the points by disjoint translates of this parallelepiped within radius $\sqrt r+r'$, then sum over the index. In rank zero the count is one. Now use $|H|/\det\Lambda\le |P|$ and Lemma~\ref{lem:sr-inner}.
\end{proof}

\section{Two compression inequalities}
\subsection{Weighted expansion}
Let $H$ be a finite abelian group and $B$ a finite nonempty subset of
$\Z^r\times H$, $r\ge1$. For each $1\le a\le |H|$ let $B_a$ consist
of the $z\in\Z^r$ whose fibre in $B$ has at least $a$ elements.
Write $D_a(B)$ for the compression of $B_a$ in coordinates $1,\ldots,r$
in that order to initial intervals starting at zero. These downsets are
nested since compression preserves inclusions. Write
\[
 w(D)=\sum_{z\in D}2^{|\{i:z_i>0\}|},\qquad
 \mathcal W(B)=\sum_{a=1}^{|H|} w(D_a(B)).
\]
In particular $\sum_a |D_a(B)|=|B|$.

\begin{lemma}\label{lem:exact-weight}
For finite nonempty $B,C\subset\Z^r\times H$,
\[
 |B+C|\ \ge\ \min\big(\mathcal W(B),\mathcal W(C)\big).
\]
\end{lemma}
\begin{proof}
For a finite nonempty downset $D\subset\Z_{\ge0}^r$ put
\[
 V(D)=\bigcup_{z\in D}\prod_{i=1}^r[0,z_i+1/2].
\]
Its volume is $2^{-r}w(D)$. Indeed, partition each positive half-axis
into intervals indexed by $a\ge0$, taking $[0,1/2]$ at zero and
$(a-1/2,a+1/2]$ for $a>0$. The product cells present have indices
exactly in $D$. For two such downsets $D,E$ we have
\[
 V(D)+V(E)\subseteq \bigcup_{u\in D+E}(u+[0,1]^r)
\]
since $D+E$ is downward closed. By Brunn--Minkowski and the
arithmetic--geometric mean inequality,
\[
 |D+E|\ge 2^r\sqrt{\operatorname{vol}(V(D))\operatorname{vol}(V(E))}
          =\sqrt{w(D)w(E)}.
\]

Exchange $B,C$ if necessary so that $w(D_1(B))\le w(D_1(C))$.
Every point of $B_a+C_1$ has a fibre in $B+C$ of size at least $a$,
by translating a fibre of $B$ by one element of a fibre of $C$.
Simultaneous line compression of two subsets of $\Z^r$ cannot
increase their sumset. Indeed each pair of parallel nonempty lines
of sizes $u,v$ contributes at least $u+v-1$ sums, whereas the
compressed contributions to any one output line are nested intervals
of these lengths. Thus
\[
 |B_a+C_1|\ge |D_a(B)+D_1(C)|\ge w(D_a(B)),
\]
where the last step uses nesting, with empty levels immediate.
Summation over $a$ proves the lemma.
\end{proof}

\subsection{Compressing circle coordinates}

Let $\Omega=\T^s\times\R^{r-s}$, where $0\le s\le r$ and
$\T=\R/\Z$. Use Haar probability on the circles and Lebesgue
measure on the real axes. Identify each circle with $[0,1)$.

\begin{lemma}\label{lem:angular-torus}
Let $E,F\subset\Omega$ be finite unions of bounded half-open
rectangles (closed at the left, open at the right). Compress each set along the first $s$ coordinates
in order, replacing every circle fibre by the initial interval
of the same measure. Each compression preserves measure and
does not increase the measure of any coordinate projection or
of the sumset. If no point of either final set has more than $b$
circle coordinates above $\eta$, with $0<\eta\le1/8$ and $0\le b\le s$, then
\[
 |E+F|\ge 2^{r-b}e^{-4s\eta}\min(|E|,|F|).
\]
\end{lemma}

\begin{proof}
Use intervals closed on the left throughout. Fix the values of all
coordinates except the one being compressed. Any pair of nonempty
fibres of lengths $a,c$ has sum of measure at least $\min(1,a+c)$
by the circle sum inequality. For these finite unions of intervals
the inequality follows by applying Cauchy--Davenport to their points
on a grid of prime order $p$, dividing by $p$ and taking $p$ to
infinity. After compression the sums contributing to the same
output fibre are nested intervals of these lengths. This proves the
sumset assertion by integration.

If a projection deletes the compressed coordinate it stays unchanged.
Otherwise the unions of parallel fibres in the projection become
nested intervals with union of measure at most the previous one.
Subsequent compressions preserve the downward closure in previously
compressed coordinates by nesting.

On each circle fix $[0,\eta]$ and map $[\eta,1)$ linearly to
$[\eta,1/2)$. Leave the real coordinates unchanged. This injective
map decreases the circle coordinates weakly, so it sends each
compressed set into itself. Its Jacobian on either set is at least
\[
 \left(\frac{1/2-\eta}{1-\eta}\right)^b\ge 2^{-b} e^{-4s\eta}
\]
almost everywhere.
The images add without wrap. Ordinary Brunn--Minkowski in $\R^r$
now gives the displayed lower bound, also when $s=0$.
\end{proof}

\section{Dual coordinates of the relation lattice}

Use the normalized lattice $\Lambda$ and kernel $\mathcal K$
of Lemma~\ref{lem:sr-project} for a proper coset box $P$ of rank
$r\ge1$. Suppose $A$ is covered by $N$ translates of $P$. Write
\[
 D=\log(N|P|/|A|),\qquad U=\log N,\qquad
 R=r\log((2+r)/\varepsilon).
\]
Both $D$ and $U$ are nonnegative. If $\mathcal K$ has rank $s$,
let $\mu_1\le\cdots\le\mu_s$ be its Euclidean successive minima.
Properness implies $\mu_i>2$, since each lattice vector in
$[-2,2]^r$ is a difference of parameters of $P$.

There is a basis $\beta_1,\ldots,\beta_s$ of the dual lattice
$\mathcal K^*$ in the span of $\mathcal K$ satisfying
\begin{equation}\label{eq:angular-dual}
 \prod_{i\in I}\mu_i\|\beta_i\|_2\le (2+r)^{O(r)}
 \qquad\text{for every } I\subseteq\{1,\ldots,s\}.
\end{equation}
To see this, write $\nu_1\le\cdots\le\nu_s$ for the dual successive
minima. Then $\mu_i\nu_{s+1-i}\ge1$ since two independent families
of sizes $i,s+1-i$ cannot be orthogonal and all the pairings are
integers. The packing argument of Lemma~\ref{lem:sr-inner} applied
to the lattice and its dual gives
$\prod_i\mu_i\nu_{s+1-i}\le(2+r)^{O(r)}$, using reciprocity of
covolumes. Thus the same upper bound holds for any subproduct.
Take independent dual vectors $v_i$ realizing $\nu_i$. Inside their
successive spans the lattice grows by a free quotient of rank one.
Choose a generator modulo the previous span. Its perpendicular
component has length at most $\nu_i$, since $v_i$ lies outside
the previous span. Subtract integer combinations of
$v_1,\ldots,v_{i-1}$ to reduce its parallel component to length
at most $\tfrac12\sum_{a<i}\nu_a$. This constructs a lattice
basis whose $i$th vector has length at most $(1+r)\nu_i$.
Reverse the order to obtain \eqref{eq:angular-dual}.

Write $\beta(z)=(\langle\beta_i,z\rangle)_{i=1}^s$.
It maps $\mathcal K$ bijectively onto $\Z^s$.
For the homomorphism
\[
 \psi:\Lambda\times H\to G,\qquad
 \psi(z,u)=u+\sum_i l_i z_i x_i,
\]
let $G_0$ denote its image. Projection of $\ker\psi$ onto
$\Lambda$ identifies that kernel with $\mathcal K$.
The map $\psi(z,u)\mapsto\beta(z)\pmod{\Z^s}$ is therefore a
well-defined homomorphism $\chi:G_0\to\T^s$.

Set $a_i=2\sqrt r\,\|\beta_i\|_2$, $\delta_i=\min(a_i,1/8)$,
$w_i=a_i+\delta_i$ and $\Delta=\prod_i\delta_i$.
The range of the $i$th linear functional on the parameter box
has length at most $a_i$. Equation~\eqref{eq:angular-dual}
and $\mu_i>2$ give
\begin{equation}\label{eq:angular-size}
 \prod_{i\in I} w_i\mu_i\le(2+r)^{O(r)}
 \quad\text{for all }I,\qquad
 \prod_i w_i\le(2+r)^{O(r)}\Delta.
\end{equation}
For the second inequality, $w_i/\delta_i=2$ when $a_i\le1/8$
and $w_i/\delta_i\le16a_i$ otherwise.
All empty products equal one.

\section{The two ordered lists}
We now work with a cover as in the previous section, using
$j=\lfloor\kappa+\varepsilon\rfloor$ from Theorem~\ref{thm:angular-rank}.

Suppose $r>j$. Let $b_i=2l_i+1$ and number the axes in increasing
order of $b_i$. Write $[q]=\{1,\ldots,q\}$, and put
\[
 \xi=\varepsilon(\log2)/32,\qquad
 \eta=\xi/(4r),\qquad
 Z=R+r\log(2+D+U).
\]
We seek two subsets $I\subseteq[r]$, $J\subseteq[s]$ whose total
size is at least $r-j$. They will give savings when fixing short
axes and when projecting short relations, respectively. What
matters is the saving on every initial segment, since choosing the
right segment will keep the total cost nearly constant.

We first give an elementary covering observation. If $B\subseteq A$,
$|B|\ge\theta|A|>0$, and $B$ is covered by $M$ translates of a
proper box $P'$ of rank at most $r$, then
\begin{equation}\label{eq:prefix-ruzsa}
 A\text{ is covered by at most } K M 6^r/\theta
 \text{ translates of }P'.
\end{equation}
Indeed the Ruzsa triangle inequality and the box count give
\[
 |A+P'|\le |A+B|\,|P'-B|/|B|
 \le K\theta^{-1} M 2^r |P'|.
\]
A maximal disjoint family of translates of $P'$ centered in $A$
covers $A$ on replacing $P'$ by $P'-P'$, itself covered by at most
$3^r$ translates of $P'$. For the triangle inequality, fix one
representation of every $a+x\in A+P'$. The pairs $(a+b,x-b)$
are then distinct as the sum and $b\in B$ vary.

Define $\beta_{s+1},\ldots,\beta_r$ by taking an orthonormal basis
of the orthogonal complement of the span of $\mathcal K$.
For $i>s$ put $a_i=\delta_i=2\sqrt r$, $w_i=a_i+\delta_i$.
Write $\widetilde\beta(z)$ for the full list of $r$ coordinates
$\langle\beta_i,z\rangle$, and $\widetilde\chi$ for the homomorphism
on $G_0$ given by reducing the first $s$ coordinates modulo one.
The space of window positions is
\[
 \Omega=\T^s\times\R^{r-s},\qquad \Delta_*=\prod_{i=1}^r\delta_i,
\]
with Haar probability on each circle and Lebesgue measure on the
real factors.

Choose coset representatives $g_c$ of $G_0$ in $G$. Assign each
element of $A$ to one covering translate, forming disjoint pieces
$A_n\subseteq y_n+P$ for $1\le n\le N$. Ignore pieces smaller
than $\xi|A|/N$, losing at most $\xi |A|$ points.
Write $A_*$ for the surviving union and keep only its pieces.

\subsection{Moving windows and the first list}

For $t\in\Omega$, take representatives in $[0,1)$ on the circular
axes and let
\[
 B_c(t)=\{(z,h')\in\Lambda\times H:
       g_c+\psi(z,h')\in A_*,\
       \widetilde\beta(z)\in t+\textstyle\prod_{i=1}^r(0,\delta_i]\}.
\]
For each element of $A_*$ in the coset the lifts have the same real
coordinates, and the first $s$ coordinates run through all integer
translates of one vector, once each. Thus each element has at most
one lift per window, and
\begin{equation}\label{eq:prefix-average}
 \sum_c\int_\Omega |B_c(t)|\,dt=\Delta_* |A_*|.
\end{equation}
Only finitely many lifts occur, since the angle representatives
are bounded and $A_*$ is finite. Let $W_c(t)=\mathcal W(B_c(t))$
in the integer coordinates $l_i z_i$, with zero weight for an empty
set. Use the compression order $r,r-1,\ldots,1$ for all the sets
in Lemma~\ref{lem:exact-weight}, which is allowed by reindexing.
All positive superlevel sets are finite unions of bounded half-open
rectangles by the window condition.

Choose $I\subseteq[r]$ of maximum size such that the integrated
count of compressed points with zeros on all of $I$, summed over
all height levels and all cosets, is at least
$\xi 2^{-r}\Delta_*|A|$. This is possible by
\eqref{eq:prefix-average}. Taking the union over at most $2^r$ larger
patterns shows
\begin{equation}\label{eq:prefix-weight}
 \sum_c\int W_c(t)\,dt\ge (1-2\xi)2^{r-|I|}\Delta_*|A|.
\end{equation}

For each $q\in[r]$, let $f_n$ be the maximum size of a fibre in
$A_n$ with the first $q$ parameters fixed in the translate $y_n+P$.
This is well defined by properness. We claim that
\begin{equation}\label{eq:prefix-fibre}
 |A|\le \exp(O(Z))\left(\prod_{i\in[q]\setminus I} b_i\right)
 \sum_n f_n .
\end{equation}

Fix $c,t$. The original parameter boxes of the pieces in coset $c$
have lifts translated by the kernel of $\psi$. Call a lift of a
box active when its containing rectangle in the
$\widetilde\beta$-coordinates meets the window. Here we take
rectangles centered at the lifts of $y_n-g_c$, with side lengths
$a_i$. This contains every parameter point of the box by
Cauchy--Schwarz. For each piece, the number of active lifts is at
most $\prod_{i\le s}(2+w_i)\le (2+r)^{O(r)}$ by
\eqref{eq:angular-size} and $\mu_i>2$. Its integral over $t$ is
at most $\prod_{i=1}^r w_i\le (2+r)^{O(r)}\Delta_*$.
Indeed, the kernel translates the angular coordinates by all of
$\Z^s$, so summing over these shifts unfolds the integral to
$\R^r$. There the allowable window positions form a rectangle of
the indicated side lengths, up to endpoints.

Represent the $H$-fibres by one height coordinate starting at zero,
so all levels are counted at once. In a compressed downset the
count with coordinates $I\cap[q]$ zero is exactly its projection
size after deleting these coordinates. This projection size cannot
increase under any compression. For a deleted coordinate the
projection stays unchanged, and otherwise unions of parallel fibres
become nested intervals. Hence we can upper bound the count by
projecting immediately after compressing the long axes $r,\ldots,q+1$.

Fix the surviving short coordinates $v$ on $[q]\setminus I$.
The projected fibre over $v$ is a union of downsets in the long
coordinates and the height. They are indexed by the choices of
the omitted short coordinates. Write $F_v$ for the sum of $f_n$
over active lifts whose boxes permit $v$, including multiplicities.
Each of these downsets has at most $F_v$ points. Indeed fixing
all $q$ short coordinates before the long compressions leaves at
most $f_n$ points per compatible lift, and the long compressions
preserve this count. The downsets are contained in an initial rectangle
with exactly
\[
 N_{\rm box}=|H|\bigl(N(2+r)^{C r}\bigr)^{r-q}\prod_{i>q} b_i
\]
integer points, for a sufficiently large absolute integer $C$. In fact on axis $i>q$ the original number of different
coordinate values is at most $b_i$ times the number of active lifts.
After compression the values span at most that many initial integers.

If $F_v>0$ it satisfies
\[
 F_v\ge\frac{\xi |A|}{N\prod_{i\le q} b_i}
 =\xi e^{-D}|H|\prod_{i>q} b_i
\]
by the deletion of small pieces. The union over the omitted short
coordinates has size at most $\exp(O(Z))F_v$. To see this, each
point $z$ of the union satisfies $\prod_i(z_i+1)\le F_v$ by downward
closure in its own downset. Thicken such points by disjoint unit
cubes and rescale the containing rectangle to the unit cube of
dimension $m'=r-q+1$. The product of the new coordinates is then
at most $F_v/N_{\rm box}$. If $F_v<N_{\rm box}$, the volume of this region is
\[
 \frac{F_v}{N_{\rm box}}\sum_{a=0}^{m'-1}
      \frac{\log^a(N_{\rm box}/F_v)}{a!},
\]
by integrating one coordinate at a time, or by taking negative
logarithms of independent uniforms. Since
$\log(N_{\rm box}/F_v)\le D+\log(1/\xi)+r(U+C r\log(2+r))$,
the sum is at most $m'\max(1,\log(N_{\rm box}/F_v))^{m'-1}
=\exp(O(Z))$ as $m'\le r+1$. Multiplying by $N_{\rm box}$ proves the bound. The cases $F_v=0$ and
$F_v\ge N_{\rm box}$ are immediate.

Now sum over $v$. Each active lift contributes its $f_n$ at most
$\prod_{i\in[q]\setminus I} b_i$ times. Integrating over $t$ and
summing over cosets, the bound on the integral of active lifts
and the choice of $I$ give \eqref{eq:prefix-fibre}.

Take one maximizing fibre per piece. Their disjoint union $B$
has size $\sum_n f_n$ and is covered by $N$ translates of the box
obtained after fixing the first $q$ axes. Apply
\eqref{eq:prefix-ruzsa} and use $\log K\le r\log2$.
The resulting box and translate count have parameters
\begin{align}
 r'&=r-q,\qquad
 U'\le U+\sum_{i\in[q]\setminus I}\log b_i+O(Z),\nonumber\\
 D'&\le D-\sum_{i\in I\cap[q]}\log b_i+O(Z).
 \label{eq:prefix-axis}
\end{align}
In particular $\sum_{i\in I}\log b_i\le D+O(Z)$ by taking $q=r$.

\subsection{Compressing the window positions}

For a coset $d$ let $M_d(v)$ count elements $y\in A+A$ in that
coset such that
\[
 \widetilde\chi(y-g_d)\in v+\textstyle\prod_{i=1}^r(0,2\delta_i]
 \quad\text{in }\Omega.
\]
Thus $\sum_d\int M_d(v)\,dv=2^r\Delta_*|A+A|$.
For $d=c+c'$ set $\omega=\widetilde\chi(g_c+g_{c'}-g_d)$. We have
\begin{equation}\label{eq:prefix-sum}
 M_d(t+t'+\omega)\ge\min(W_c(t),W_{c'}(t')) .
\end{equation}
Indeed $\psi$ is injective on $B_c(t)+B_{c'}(t')$.
A difference in its kernel has integral angular coordinates of
magnitude at most $2\delta_i<1$, hence vanishes. Apply
Lemma~\ref{lem:exact-weight}.

For every $y>0$ and $c$ let $E_c(y)=\{t\in\Omega: W_c(t)\ge y\}$.
Compress all these sets along the circle axes $1,\ldots,s$ in
that order as in Lemma~\ref{lem:angular-torus}, leaving the real
axes untouched. Let $J\subseteq[s]$ be a largest set of circle
coordinates that exceed $\eta$ simultaneously at a point of some
compressed $E_c(y)$. Such a point exists by
\eqref{eq:prefix-weight}, allowing $J$ empty when necessary.
For any two of the superlevel sets $E,F$,
\[
 |E+F|\ge 2^{r-|J|}e^{-4s\eta}\min(|E|,|F|).
\]
For each $y>0$ take $c$ with $|E_c(y)|$ largest. By
\eqref{eq:prefix-sum}, the level set of $M_{c+c'}$ at $y$ contains
a translate of $E_c(y)+E_{c'}(y)$. Sum over $c'$ using distinct
output cosets and then integrate in $y$. By
\eqref{eq:prefix-weight},
\[
 2^r\Delta_*|A+A|
 \ge 2^{r-|J|} e^{-4s\eta}
     (1-2\xi)2^{r-|I|}\Delta_*|A|.
\]
Since $-\log(1-2\xi)\le4\xi$, $4s\eta\le\xi$ and $5\xi<\varepsilon\log2$, we conclude
\begin{equation}\label{eq:prefix-excess}
 |I|+|J|\ge r-j .
\end{equation}

\subsection{Savings from short relations}

Fix $1\le q\le s$ and a superlevel set $E_c(y)$ witnessing $J$.
Immediately after the first $q$ angular compressions, some point
already had coordinates exceeding $\eta$ on $J\cap[q]$. Later
compressions do not add any new tuples on the first $q$ axes.
Fix the remaining $r-q$ coordinates of that earlier point.
In the resulting fibre the first $q$ compressions acted internally,
producing a downset. Its projection onto $J\cap[q]$ has measure
at least $\eta^{|J\cap[q]|}$, with measure one for the nonempty
projection to dimension zero.

Let $M$ count the pieces $A_n$ in this coset that contribute some
element to a window at these fixed remaining coordinates. For each
piece, the possible window positions in any circle coordinate $i$
lie in an arc of length at most $w_i$, with the entire circle allowed
if $w_i\ge1$. This is because its parameter box has coordinate
range at most $a_i$. Since the compressions on the fibre do not
increase its projection measures,
\[
 \eta^{|J\cap[q]|}
 \le M\prod_{i\in J\cap[q]} w_i .
\]
It follows from \eqref{eq:angular-size} that
\begin{equation}\label{eq:prefix-cluster}
 \log M\ge\sum_{i\in J\cap[q]}\log\mu_i-O(R).
\end{equation}
In particular the full selected sum is at most $U+O(R)$.

Let $\gamma_1,\ldots,\gamma_s$ be the basis of $\mathcal K$
dual to $\beta_1,\ldots,\beta_s$, and let
$V_q=\operatorname{span}(\gamma_1,\ldots,\gamma_q)$.
Write $\pi$ for orthogonal projection onto $V_q^\perp$.
The lattice generated by $\beta_{q+1},\ldots,\beta_s$ is dual to
$\pi\mathcal K$ in its span. Hence, denoting the covolume of this
list by $d_q$,
\begin{equation}\label{eq:prefix-det}
 \det(\mathcal K\cap V_q)=\det\mathcal K\,d_q
 \le (2+r)^{O(r)}\prod_{i\le q}\mu_i.
\end{equation}
Indeed $\det\mathcal K\le\prod_i\mu_i$ using independent vectors
attaining the minima, and $d_q\le\prod_{q<i\le s}\|\beta_i\|_2$,
so \eqref{eq:angular-dual} applies.

All $M$ pieces fit after projection in a single bounded region,
up to a common translation. Choose one contributing element as
basepoint and choose a lift relative to $g_c$ in its contributing
window. In every other contributing piece do the same, using
the same fixed values for the last $r-q$ window coordinates.
For any further element of a piece use the lift obtained from its
contributing point by adding their parameter difference in the
original box. This changes coordinate $i$ by at most $a_i$.
After subtracting the basepoint lift and projecting, each first
component therefore belongs to
\[
 Q_q=\{z\in V_q^\perp:
       |\langle\beta_i,z\rangle|\le 2a_i
       \ \text{for }q<i\le r\}.
\]
Here all these linear functionals annihilate $V_q$, and windows
of width $\delta_i\le a_i$ with the same starting coordinate use
the same real representatives.

The body $Q_q$ contains the radius-$\sqrt r$ ball in $V_q^\perp$
and has volume at most $(2+r)^{O(r)}$. Indeed its volume is
\[
 (8\sqrt r)^{r-q}
 \frac{\prod_{q<i\le s}\|\beta_i\|_2}{d_q},
 \qquad
 \frac{\prod_{q<i\le s}\|\beta_i\|_2}{d_q}
 \le\det\mathcal K\prod_{i\le s}\|\beta_i\|_2
 \le (2+r)^{O(r)}.
\]
The middle inequality follows by adjoining the first $q$ vectors
and bounding the successive heights by their lengths. Thus
$Q_q$ can be covered by $(2+r)^{O(r)}$ balls of radius
$\sqrt r/2$. To see this, pack disjoint balls of radius
$\sqrt r/4$ with centers in $Q_q$. Each has volume at least
$2^{-(r-q)}$ by an inscribed cube and all lie in $2Q_q$.
Take a maximal such packing and double the radii. The
zero-dimensional case requires just one point.

Apply the projection construction of Lemma~\ref{lem:sr-project}
starting at $V_q$, including any further projections for properness.
These preserve the covering by balls of radius $\sqrt r/2$.
In each occupied ball subtract one projected lattice representative
to put all differences in the radius-$\sqrt r$ ball. The resulting
differences in $G$ belong to the proper progression in that lemma,
since the projected lattice coordinates determine their images
modulo the enlarged subgroup. Thus the union $B$ of the $M$ whole
pieces is covered by $(2+r)^{O(r)}$ translates of the resulting
inner box. It has $|B|\ge M\xi|A|/N$. By
\eqref{eq:prefix-ruzsa}, \eqref{eq:prefix-cluster},
\eqref{eq:prefix-det} and Lemma~\ref{lem:sr-project},
the new cover satisfies
\begin{align}
 r'&\le r-q,\qquad
 U'\le U-\sum_{i\in J\cap[q]}\log\mu_i+O(R),\nonumber\\
 D'&\le D+\sum_{i\in[q]\setminus J}\log\mu_i+O(R).
 \label{eq:prefix-relation}
\end{align}

\section{Choosing how many dimensions to remove}

\begin{proof}[Proof of Theorem~\ref{thm:angular-rank}]
Start with the proper box of rank $O(\kappa)$ and
$D+U=O(\kappa\log L)$ obtained from \cite[Theorem 4]{cover} as above and
Lemma~\ref{lem:sr-inner}. Indeed the inner box has no larger size,
and the lemma adds only $O(\kappa\log L)$ to the log translate count. Put
\[
  B_0=1+\log\frac{L}{1+h},\qquad \tau=\frac{1}{100 B_0},
  \qquad V=D+U .
\]
At each step with $e=r-j>h$ we will reduce the rank using either
\eqref{eq:prefix-axis} or \eqref{eq:prefix-relation}.

By \eqref{eq:prefix-excess}, one of the lists
$(\log b_i)_{i=1}^r$, $(\log\mu_i)_{i=1}^s$ has at least $e/2$
marked indices, marking $I$ in the first and $J$ in the second.
Call that list $c_1\le\cdots\le c_n$, and let $n_*(q)$ count its
marks through index $q$. With an absolute $C$ large enough,
the total weight of all marks is at most $V+CZ$, and for each
$1\le q\le n$ there is a reduction with
\begin{equation}\label{eq:prefix-balance}
 r'\le r-q,\qquad
 V'\le V+\sum_{i=1}^q c_i(1-2\,\mathbf 1_{\{i\ \mathrm{marked}\}})+CZ.
\end{equation}

Maximize $F(i)=2n_*(i)-(1-\tau)i$ for $0\le i\le\min(e,n)$
and take a maximizing index $q$. If $F(q)\le\tau e/2$, then
$n\ge e$, since otherwise $F(n)\ge e-(1-\tau)n>\tau e$.
For every $0\le i<e$ the number of marks beyond $i$ is at least
\[
 \frac{e-(1-\tau)i-\tau e/2}{2}
 \ge \frac{e-i}{4}.
\]
Put $c_0=0$. Multiply these bounds by $c_{i+1}-c_i$ and sum
from $i=0$ to $e-1$. Each mark at position $a$ contributes
$c_{\min(a,e)}\le c_a$ to the weighted count. Consequently
$\sum_{i\le e}c_i\le4(V+CZ)$. In this case use the reduction
of length $e$ in \eqref{eq:prefix-balance}, reaching rank at
most $j$ with $V'\ll V+Z$.

Otherwise $F(q)>\tau e/2$, so $q\ge\tau e/4$. In every final
segment of $[q]$ the proportion of marks is at least $(1-\tau)/2$,
since $F(q)\ge F(i)$ for every $i<q$. This is
also true with the nondecreasing weights $c_i$, since their
restriction to $[q]$ is a nonnegative linear combination of
indicators of final segments. The sum with signs in
\eqref{eq:prefix-balance} is therefore at most
$\tau\sum_{i\le q}c_i$.

If $q\le e/4$ at least $e/4$ marks follow index $q$, giving
$c_q\le4(V+CZ)/e$. If $q>e/4$, the weighted proportion gives
$\sum_{i\le q}c_i\le 2(V+CZ)/(1-\tau)$. In both cases
\[
 V'\le (1+16\tau q/e)V+O(Z),\qquad q\ge\tau e/4 .
\]
Continue until the rank is at most $j+h$. The sum of $q/e$ over
these steps is $O(B_0)$. Indeed before the last step each term is
at most $\log(e/e')$ where $e'=r'-j$ is the next excess, and
$e'\ge h+1$ while we continue. The last term is at most one.
Thus there are $O(B_0^2)$ steps and the product of the displayed
multipliers is bounded absolutely. There may also be one terminal
step costing at most an absolute factor apart from $O(Z)$.

The rank decreases strictly at every step, so the run is finite.
Write $V_*$ for the largest cost $V$ encountered. Since every
rank is $O(\kappa)$ we obtain
\[
 V_*\ll \kappa B_0^2
    \left(\log(L/\varepsilon)+\log(2+V_*)\right).
\]
Divide by $\kappa B_0^2$ and write the quotient as $x$. We have
$\log(2+V_*)\le O(\log L)+\log(2+x)$, so
$x\ll\log(L/\varepsilon)$ by absorption, using $\log(2+x)=o(x)$ as $x\to\infty$. The final box therefore
has rank at most $j+h$ with
\[
 D+U\ll \kappa\log(L/\varepsilon)
       \left(1+\log\frac{L}{1+h}\right)^2 .
\]

It remains to normalize the size and order of properness.
Write $P,H,r$ for the box, subgroup and rank at termination. If $|H|\le |A|$, shrink side lengths one unit at a time until the size is at most $|A|$. If a shrink occurred the final size is at least $|A|/3$ since each unit shrink loses a factor at most three. Interval covers cost at most $2^r$ times the ratio of sizes. Replacing each remaining $l_i$ by $\lfloor l_i/m\rfloor$ costs at most $(3m)^r$ more translates and gives $m$-properness. Delete zero radii.

If $|H|>|A|$, take consecutive members $H_0<H_1$ in a composition series of $H$ with $|H_0|\le |A|<|H_1|$. Let $p'=|H_1|/|H_0|$ be prime, take $x$ generating this quotient and set $l=\lfloor |A|/(4m|H_0|)\rfloor$. The box $H_0+([-l,l]\cap\Z)x$, with the radius deleted if $l=0$, is $m$-proper since $2ml<p'$, and its size lies between $|A|/(4m)$ and $|A|$. Each $H_1$ coset is covered by $\lceil p'/(2l+1)\rceil$ translates, at total cost at most $8m|P|/|A|$ in $P$. This is allowed since $j\ge1$ and $8m\le3(3m)^{j+h}$.
In either case $\log(|P|/|A|)\le D$ and the previous translates
cost $e^U$, giving the theorem after absorbing $\exp(O(r))$ in the stated bound.
\end{proof}

\section{The small-doubling endpoint and a bound for dilates}
The restriction $K\ge2$ avoids a genuine issue at rank zero.
For example, take subsets of prime cyclic groups of size tending to
infinity and density tending to $3/4$. Their doubling is eventually at
most $3/2$. A rank-zero coset box of size at most the given set must
be a singleton, so no bounded number of its translates suffices.
For $1\le K<2$ the theorem still gives a rank-one bound by taking
$K=2$ and $0<\varepsilon<1$.

\begin{corollary}\label{cor:sr-height}
Let $|A+A|\le K|A|$, $K\ge2$. Fix $0<\rho\le1$ and suppose $\kappa$ is sufficiently large in
terms of $\rho$. There is a symmetric proper coset box of rank at
most $(1+\rho)\kappa$ and size at most $|A|$ covering $A$ by
$L^{O_\rho(\kappa)}$ translates. For integers $k\ge1$ and $\lambda_1,\ldots,\lambda_k$ with
$|\lambda_i|\le 2^b$, $b\ge0$, write $\lambda\cdot A=\{\lambda a:a\in A\}$. Then
\[
 \left|\sum_{i=1}^k\lambda_i\cdot A\right|
 \le |A|K^{(1+\rho)b+O_\rho(k\log L)} .
\]
\end{corollary}
\begin{proof}
Take $\varepsilon=m=1$ and $h=\lfloor\rho\kappa/2\rfloor$.
Each fixed choice of the $k$ translates contributes at most
$|H|\prod_i (2k2^b l_i+1)\le |P|(k2^b)^r$ points. Multiply by the $k$th power of the translate count. Here
$r\le(1+\rho)\kappa$, so $2^{br}\le K^{(1+\rho)b}$, and
$r\log k=O(\kappa k)$.
\end{proof}

The leading coefficient one in the rank bound is necessary for a translate count bounded in terms of $K$ and $m$ alone. Take $A=[0,n)^j\cap\Z^j$ and $K=2^j$. Each translate of a box of rank below $j$ lies in a proper affine subspace and meets $A$ in at most $n^{j-1}$ points by projection onto suitable coordinates. Let $n$ grow for fixed $j$. For the height coefficient take $A=[0,2^b)\cap\Z$ with positive integer $b$ and the pair $1,2^b$. Its sumset has $|A|\,2^b$ points and the doubling ratio tends to two. For a comparison at arbitrarily large fixed $K=2^j$, take the $j$-fold product.

\clearpage
\section*{Two bounds checked in Lean}
The distinction between one translate and many matters for the proof.
Here are the bounds obtained without any moving-window hypothesis.
Keep $K\ge2$, $|A+A|\le K|A|$, $0<\varepsilon\le1$, $j=\lfloor\kappa+\varepsilon\rfloor$
and let $m\ge1$ be an integer. In both cases we cover $A$ by translates of
one symmetric $m$-proper coset box of size at most $|A|$.

\subsection*{Arbitrary finite sets}
Put $D=10^{32}$ and $b=\lfloor D\kappa\rfloor$. We can take rank at most
$b$ and at most
\[
 (3m)^b\exp(10^{67}\kappa\log L)
\]
translates. The pinned proof of the starting cover in \cite{cover}
gives a proper convex coset progression of rank $d\le D\kappa$.
Both the logarithm of the translate count and the logarithm of the
ratio of its size to $|A|$ are at most $D\kappa\log L$. The discrete
proof of Lemma~\ref{lem:sr-inner} in Lean costs at most $(24(d+1))^d$
translates, with log cost at most $49D^2\kappa\log L$. Thus we have
$A\subset T+P$ with $P$ proper of rank at most $b$ and
$\log(|T|^2|P|/|A|)\le 10^{66}\kappa\log L$.

For a proper box $P$ of rank at most $b$, $b\ge1$, we can take an
$m$-proper box $Q\subset P$ of rank at most $b$ with
\[
 |Q|\le |A|,\qquad \min(|P|,|A|)\le 3(2m)^b|Q|.
\]
Indeed, stop shrinking at the size cutoff as above and divide the
radii by $m$, rounding down. Each side loses a factor at most $2m$.
The oversized subgroup case costs at most $4m$. A maximal disjoint
family of translates of $Q$ centred in $A$ has at most $|A+Q|/|Q|$
members. The same centres cover $A$ by $Q-Q$, which takes at most
$3^b$ translates of $Q$. Now $|A+Q|\le |T|2^b|P|$ and
$|A|\le |T||P|$, giving at most $(3m)^b12^b|T|^2|P|/|A|$
translates as required.

\subsection*{One translate of a $2$-proper box}
If $A\subset a+P$ for such a box of rank $r$, we can take rank at
most $j$ and at most
\[
 24(6m)^j4^r\,\frac{|P|}{\varepsilon|A|}
\]
translates. Lift $A-a$ to its parameters $B\subset\Z^r\times H$.
The parametrization is injective on doubled radii, so Lemma~\ref{lem:exact-weight} gives
$\mathcal W(B)\le |B+B|=|A+A|\le K|A|$.

For $r=0$ the same inequality follows from
$\mathcal W(B)=|B|\le |B+B|$ by translation.

Choose $I$ of largest cardinality whose coordinates vanish
simultaneously at least $\varepsilon|A|/(8\cdot2^r)$ times in the
compressed levels, counting levels separately. Each larger exact
zero set occurs fewer times, so together they account for at most
$\varepsilon|A|/8$ points.
Hence $2^{r-|I|}(1-\varepsilon/8)\le K$ and $r-|I|\le j$.
Setting the coordinates in $I$ to zero gives a subbox $P_0$ of
size at least $\varepsilon|A|/(8\cdot2^r)$, since at each level
compression cannot increase the projection onto the other coordinates.
Apply the cutoff to $P_0$ with $b=j$, then pack as before using
$|A+Q|\le 2^r|P|$. This gives the displayed count.

The lift can fail for several translates. With generators $1,9,81$
and radii one, $27$ translates of a $2$-proper box tile $[0,729)\cap\Z$.
The centres have digits in $\{1,4,7\}$. This interval has $1457$ sums. Its base-nine digit vectors have
$17^3=4913$ sums because carries no longer identify them.

\clearpage
\section*{Contributions and use of AI}
Mack Grenfell directed the work. GPT-6.3 Astra (Codex) found the
arguments and drafted and wrote the paper. Each core step received
one independent AI check by hand derivation. Claude Opus checked
the starting cover in \cite{cover}. Claude Sonnet checked the
geometric lemmas, both lists of savings, the iteration and the
final normalization. The original tests sampled window
positions and checked finite cases of the list estimates.

Codex added the preceding two bounds, extended the Lean proofs and
wrote tests of compression, subgroup cutoffs, properness and carries.
Separate Codex agents developed parts of the geometry and checked
the argument for one translate. No person has checked the proofs.
This paper has not been peer reviewed.

Lean proves the two bounds on the preceding page, including size
normalization. For Theorem~\ref{thm:angular-rank} it also verifies
weighted expansion, dual lattice and projection constructions,
a finite grid version of angular expansion, and the deductions
from window estimates to both savings and the final bound.
The construction of the moving windows with the required mass,
fibre, cluster and uniform error estimates remains a paper argument.
The general sharp rank bound is therefore conditional in Lean.
\par\smallskip\noindent\url{https://github.com/macklpgr/covering-rank}

\end{document}